\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Subnormal Series, Zassenhaus's Butterfly Lemma, Schreier Refinement, and the Jordan--H\"older Theorem for Finite Groups in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{JordanHolder.lean}, namespace \texttt{JordanHolder}) establishing the classical theory of subnormal series, composition series, and the Jordan--H\"older theorem for finite groups, together with applications to prime factorization uniqueness and the symmetric group $S_3$. Built solely on Lean's core library without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, the formalization machine-checks: (i) group laws, homomorphisms, isomorphisms, subgroups, normality, and product subgroups $HN$; (ii) quotient groups via left-coset setoids, the universal property of quotients, the First, Second (Diamond), and Third Isomorphism Theorems, the Correspondence Theorem for normal subgroups, and the characterization of simplicity of $G/N$ by maximality of $N$; (iii) Zassenhaus's Butterfly Lemma for arbitrary pairs of subnormal inclusions $A' \trianglelefteq A$ and $B' \trianglelefteq B$; (iv) subnormal series, equivalence of series as an equivalence relation, an explicit Schreier refinement of length $m n$ constructed from series of lengths $m$ and $n$, the Schreier Refinement Theorem, and the uniqueness half of the Jordan--H\"older theorem (including length equality) for arbitrary groups admitting composition series; (v) finite groups equipped with duplicate-free enumerations, Lagrange's theorem, subgroup divisibility, the quotient order formula $|G| = |G/N|\,|N|$, strict order decay for proper subgroups, and existence of composition series for every finite group; and (vi) prime-order simplicity, cyclic groups $\mathbb{Z}/n\mathbb{Z}$ with explicit prime-filtered composition series, uniqueness of prime factorization deduced as a corollary of Jordan--H\"older, and a complete non-abelian verification on $S_3 \trianglerighteq A_3 \trianglerighteq \{\mathrm{id}\}$. All 34 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with 3 declarations using no axioms at all).
\end{abstract}


\section{Introduction}
The Jordan--H\"older theorem is one of the foundational structure theorems of abstract algebra \cite{rotman1995,dummit2004,hungerford1974}: every finite group admits a composition series whose successive factors are simple groups, and any two composition series of the same group have equal length and isomorphic composition factors up to permutation. Its modern conceptual proof, due to Schreier and Zassenhaus, separates the argument into two clean layers: a completely general, finiteness-free refinement theorem built from Zassenhaus's Butterfly Lemma, and an existence proof for finite groups proceeding by induction on group order via Lagrange's theorem and maximal proper normal subgroups.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{JordanHolder.lean}, namespace \texttt{JordanHolder}, 3{,}155 lines, 141{,}651 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 34 declarations are archived in \texttt{anc/verification.log}.

\section{Foundations: Groups, Subgroups, and Quotients}

Section~1 of \texttt{JordanHolder.lean} develops self-contained finite-list combinatorics over arbitrary types using classical decidability: membership-preserving deduplication (\texttt{dedup}), single-element erasure (\texttt{eraseOne}), cardinality bounds for duplicate-free lists (\texttt{length\_le\_of\_subset\_nodup}, \texttt{length\_eq\_of\_equiv\_nodup}), injectivity preservation (\texttt{nodup\_map\_of\_injOn}), classical filtering (\texttt{filterP}), exhaustive enumeration of $\mathrm{Fin}\,n$ (\texttt{finList}), the pigeonhole bijection lemma (\texttt{fin\_card\_eq\_of\_bijective}), and disjoint \texttt{flatMap} length formulas (\texttt{length\_flatMap\_const}, \texttt{nodup\_flatMap\_disjoint}).

Section~2 introduces a typeclass \texttt{Grp G} (in \texttt{Type 0}) with multiplication $\star$, identity $\mathbf{1}$, and inverse $(\cdot)^{-1}$, deriving cancellation laws, uniqueness of inverses, \texttt{mul\_inv\_rev}, and conjugation laws (\texttt{conj\_one}, \texttt{conj\_mul}, \texttt{conj\_inv}, \texttt{conj\_conj}). Homomorphisms (\texttt{Hom G H}) preserve $\mathbf{1}$ and inverses; isomorphisms (\texttt{MulEquiv G H}, written $G \simeq^* H$) can be assembled from bijective homomorphisms (\texttt{MulEquiv.ofBijective}) and preserve nontriviality (\texttt{MulEquiv.isNontrivial\_iff}).

Section~3 defines subgroups (\texttt{Subgroup G}) with order $\le$, subtype group structure (\texttt{Subgroup.Elem}), inclusion, trivial subgroup $\bot$, full subgroup $\top$, intersection $H \cap K$ (\texttt{inf}), restriction of a subgroup $N$ into $H.\mathrm{Elem}$ (\texttt{restrict}), preimage (\texttt{comap}), and image (\texttt{map}). Normality is expressed both globally (\texttt{Normal N}) and relatively (\texttt{NormalIn N H}, i.e., $N \le H$ and $H$ normalizes $N$). Whenever $H$ normalizes $N$, the product subset $HN = \{hn \mid h \in H,\, n \in N\}$ forms a subgroup (\texttt{prodSub H N hNorm}) in which $N$ is normal (\texttt{normalIn\_right\_prodSub}). Furthermore, if both $M$ and $N$ are normal in $H$ and $M$ normalizes $N$, then $MN = NM$ (\texttt{prodSub\_comm\_of\_normalIn}) and $MN \trianglelefteq H$ (\texttt{normalIn\_prodSub\_of\_normalIn}).

Section~4 constructs the quotient group $G/N$ (\texttt{QuotGrp N hN}) for $N \trianglelefteq G$ using the left-coset equivalence relation $a^{-1} b \in N$ (\texttt{leftCosetSetoid}), together with the canonical projection $\pi : G \to G/N$ (\texttt{quotMk}), kernel (\texttt{ker}), image (\texttt{im}), normality of kernels (\texttt{ker\_normal}), universal lifting (\texttt{quotLift}), and transport along equal normal subgroups (\texttt{quotCongr}). Writing \texttt{Subquot H N h} for the relative quotient $H/N$ whenever $N \trianglelefteq H$, we establish all classical isomorphism and correspondence theorems:

\begin{theorem}[Isomorphism, Correspondence, and Simplicity Theorems]
Let $G$ and $H$ be groups.
\begin{enumerate}
\item \textbf{First Isomorphism Theorem:} For any homomorphism $f : G \to H$, $G / \ker f \simeq^* \operatorname{im} f$ (\texttt{first\_iso\_theorem}); if $f$ is surjective, $G / \ker f \simeq^* H$ (\texttt{first\_iso\_of\_surj}).
\item \textbf{Second (Diamond) Isomorphism Theorem:} For subgroups $H, N \le G$ with $H$ normalizing $N$, we have $H / (H \cap N) \simeq^* (HN) / N$ (\texttt{second\_iso\_theorem}).
\item \textbf{Third Isomorphism Theorem:} For normal subgroups $N \trianglelefteq G$ and $K \trianglelefteq G$ with $N \le K$, we have $(G/N)/(K/N) \simeq^* G/K$ (\texttt{third\_iso\_theorem}).
\item \textbf{Correspondence Theorem:} For $N \trianglelefteq G$ and $N \le K \le G$, $K \trianglelefteq G$ if and only if $\pi(K) \trianglelefteq G/N$ (\texttt{normal\_correspondence\_iff}), with mutually inverse maps \texttt{comap\_map\_quotMk} and \texttt{map\_comap\_quotMk}.
\item \textbf{Simplicity Criterion:} Defining $G$ to be simple (\texttt{IsSimple G}) if $G$ is nontrivial and its only normal subgroups are $\bot$ and $\top$, simplicity is preserved by isomorphism (\texttt{MulEquiv.isSimple\_iff}), and $G/N$ is simple if and only if $N \ne \top$ and $N$ is maximal among proper normal subgroups of $G$ (\texttt{quot\_isSimple\_iff\_maximal}).
\end{enumerate}
\end{theorem}
\begin{proof}
Each isomorphism theorem reduces to \texttt{first\_iso\_of\_surj} via \texttt{quotCongr} after computing the kernel and surjectivity of a natural homomorphism. For~(5), the correspondence maps carry normal subgroups of $G/N$ bijectively to normal subgroups of $G$ containing $N$, so having only $\{\bot, \top\}$ as normal subgroups in $G/N$ is equivalent to $N$ being proper and maximal.
\end{proof}

We also record that a subquotient $H/N$ is nontrivial if and only if $N \ne H$ (\texttt{subquot\_isNontrivial\_iff}), and in particular $H/H$ is trivial (\texttt{subquot\_self\_not\_nontrivial}).

\section{Zassenhaus's Butterfly Lemma}

The technical centerpiece connecting arbitrary pairs of subnormal inclusions is Zassenhaus's Butterfly Lemma, formalized in Section~5 without any finiteness hypothesis.

\begin{lemma}[Zassenhaus's Butterfly Lemma]
Let $A' \trianglelefteq A$ and $B' \trianglelefteq B$ be subgroups of a group $G$. Then:
\begin{enumerate}
\item $(A \cap B')A' \trianglelefteq (A \cap B)A'$ (\texttt{butterfly\_normal\_left}), and symmetrically $(B \cap A')B' \trianglelefteq (B \cap A)B'$.
\item There is a diamond reduction:
\[
((A \cap B)A') / ((A \cap B')A') \simeq^* (A \cap B) / ((A \cap B')(A' \cap B))
\qquad (\texttt{zassenhaus\_left\_iso}).
\]
\item Consequently, there is a canonical isomorphism of subquotients:
\[
\frac{(A \cap B)A'}{(A \cap B')A'} \;\simeq^*\; \frac{(B \cap A)B'}{(B \cap A')B'}
\qquad (\texttt{zassenhaus\_butterfly}).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
First, $A \cap B$ normalizes $A'$ because $A' \trianglelefteq A$ (\texttt{normalizes\_inf\_of\_normalIn}), so both $(A \cap B)A'$ and $(A \cap B')A'$ are well-defined subgroups. To check normality in~(1), given $h \in A \cap B$, $a' \in A'$, $k \in A \cap B'$, and $c' \in A'$, rewrite
\[
a' k (a')^{-1} = k \cdot (k^{-1} a' k (a')^{-1}) \in (A \cap B')A',
\]
and conjugate the result by $h \in A \cap B$, which preserves both $A \cap B'$ (since $B' \trianglelefteq B$) and $A'$ (since $A' \trianglelefteq A$). For~(2), the composite homomorphism $\varphi : A \cap B \to ((A \cap B)A') / ((A \cap B')A')$ is surjective with kernel $(A \cap B') (A' \cap B)$; indeed, if $x = k a' \in A \cap B$ with $k \in A \cap B'$ and $a' \in A'$, then $a' = k^{-1} x \in B$, hence $a' \in A' \cap B$. Applying \texttt{first\_iso\_of\_surj} gives~(2). Finally, $A \cap B = B \cap A$ by \texttt{inf\_comm}, and $(A \cap B')(A' \cap B) = (B \cap A')(B' \cap A)$ by \texttt{prodSub\_comm\_of\_normalIn}; composing two instances of~(2) via \texttt{subquot\_congr} yields~(3).
\end{proof}

\section{Schreier Refinement and Jordan--H\"older Uniqueness}

In Section~6, a \emph{subnormal series} of length $n$ (\texttt{SubnormalSeries G}) is a finite descending chain
\[
G = H_0 \trianglerighteq H_1 \trianglerighteq \cdots \trianglerighteq H_n = \bot
\]
with $H_{i+1} \trianglelefteq H_i$ for all $i \in \mathrm{Fin}\,n$, and $i$-th factor group $s.\mathrm{factor}(i) := H_i / H_{i+1}$. Two series $s, t$ are \emph{equivalent} (\texttt{SeriesEquiv s t}) if there exists a bijection $e : \mathrm{Fin}\,s.\mathrm{len} \to \mathrm{Fin}\,t.\mathrm{len}$ with $s.\mathrm{factor}(i) \simeq^* t.\mathrm{factor}(e(i))$ for all $i$. We verify that \texttt{SeriesEquiv} is reflexive (\texttt{seriesEquiv\_refl}), symmetric (\texttt{seriesEquiv\_symm}), and transitive (\texttt{seriesEquiv\_trans}), and preserves length (\texttt{seriesEquiv\_len\_eq}) by \texttt{fin\_card\_eq\_of\_bijective}.

A series $s'$ is a \emph{refinement} of $s$ (\texttt{IsRefinement s' s}) if there is a monotone map $\mathrm{idx} : \mathrm{Fin}(s.\mathrm{len}+1) \to \mathrm{Fin}(s'.\mathrm{len}+1)$ preserving both endpoints such that $s'.\mathrm{term}(\mathrm{idx}(i)) = s.\mathrm{term}(i)$. Given two subnormal series $s$ (length $m$) and $t$ (length $r$), we construct the explicit \emph{Schreier refinement} $\mathcal{S}(s, t)$ (\texttt{schreierRefine s t}) of length $mr$ indexed by $k = i r + j$ ($0 \le i < m$, $0 \le j < r$) with terms
\[
\mathcal{S}(s, t)_k := (H_i \cap K_j) H_{i+1},
\qquad \mathcal{S}(s, t)_{mr} := \bot.
\]

\begin{theorem}[Schreier Refinement Theorem]
For any two subnormal series $s$ and $t$ of a group $G$:
\begin{enumerate}
\item $\mathcal{S}(s, t)$ is a valid refinement of $s$ (\texttt{schreierRefine\_isRefinement}).
\item $\mathcal{S}(s, t)$ and $\mathcal{S}(t, s)$ are equivalent subnormal series (\texttt{schreierRefine\_equiv}).
\item In particular, $s$ and $t$ admit equivalent refinements (\texttt{schreier\_refinement}).
\end{enumerate}
\end{theorem}
\begin{proof}
Step normality in $\mathcal{S}(s, t)$ follows from \texttt{butterfly\_normal\_left} once we compute the consecutive terms (\texttt{schreierRefine\_step\_eq}), splitting on whether $j + 1 < r$ (advancing $K_j$ to $K_{j+1}$) or $j + 1 = r$ (where $K_r = \bot$ collapses the product to $H_{i+1}$). The map $i \mapsto i r$ embeds all terms of $s$ into $\mathcal{S}(s, t)$ (handling the degenerate case $r = 0$, where $G$ is trivial). Finally, the index-transpose bijection $e(i r + j) = j m + i$ from $\mathrm{Fin}(mr)$ to $\mathrm{Fin}(rm)$ matches the $(i, j)$ factor of $\mathcal{S}(s, t)$ with the $(j, i)$ factor of $\mathcal{S}(t, s)$ via \texttt{zassenhaus\_butterfly}.
\end{proof}

A subnormal series is a \emph{composition series} (\texttt{IsCompositionSeries s}) if every factor $H_i / H_{i+1}$ is simple. Using the correspondence theorem, any intermediate subgroup $H_{i+1} \le K \le H_i$ with $K \trianglelefteq H_i$ must equal either $H_{i+1}$ or $H_i$ (\texttt{eq\_or\_eq\_of\_simple\_factor}). Consequently, in any refinement $s'$ of a composition series $s$, every term between $\mathrm{idx}(i)$ and $\mathrm{idx}(i+1)$ equals either $H_i$ or $H_{i+1}$ (\texttt{refinement\_term\_dichotomy}), so each interval contains a unique jump index $\mathrm{jump}(i)$ where the factor is nontrivial and isomorphic to $s.\mathrm{factor}(i)$, while all remaining factors are trivial (\texttt{composition\_refinement\_nontrivial}).

\begin{theorem}[Jordan--H\"older Uniqueness]
Let $G$ be any group (not necessarily finite). If $s$ and $t$ are composition series of $G$, then $s$ and $t$ are equivalent (\texttt{jordan\_holder}), and in particular $s.\mathrm{len} = t.\mathrm{len}$ (\texttt{jordan\_holder\_length\_eq}).
\end{theorem}
\begin{proof}
Apply \texttt{schreier\_refinement} to obtain equivalent refinements $s'$ of $s$ and $t'$ of $t$ via a bijection $e$ matching isomorphic factors. Since isomorphisms preserve nontriviality (\texttt{MulEquiv.isNontrivial\_iff}), $e$ restricts to a bijection between the nontrivial factors of $s'$ and those of $t'$. Composing with the injective maps $\mathrm{jump}_s$ and $\mathrm{jump}_t$ from \texttt{composition\_refinement\_nontrivial} gives a bijection $f : \mathrm{Fin}\,s.\mathrm{len} \to \mathrm{Fin}\,t.\mathrm{len}$ with $s.\mathrm{factor}(i) \simeq^* t.\mathrm{factor}(f(i))$.
\end{proof}

\section{Finite Groups, Lagrange's Theorem, and Existence}

Section~7 defines a finite group (\texttt{FinGrp G}) as a group carrying a duplicate-free list \texttt{elems} containing every element of $G$, with order $\mathrm{card}(G) := |\texttt{elems}| > 0$ (\texttt{card\_pos}). Isomorphic finite groups have equal order (\texttt{MulEquiv.card\_eq}). Subgroups and quotients inherit \texttt{FinGrp} instances (\texttt{instFinGrpSubgroup}, \texttt{instFinGrpQuot}), and we verify \texttt{card\_bot}, \texttt{card\_top}, \texttt{card\_eq\_one\_iff}, \texttt{card\_gt\_one\_iff}, \texttt{card\_le\_of\_le}, \texttt{eq\_of\_le\_of\_card\_eq}, and strict decay for proper subgroups (\texttt{card\_lt\_of\_ssubgroup}).

\begin{theorem}[Lagrange's Theorem and Quotient Order]
Let $G$ be a finite group.
\begin{enumerate}
\item For any subgroup $H \le G$, there exists $k \in \mathbb{N}$ such that $|G| = k \cdot |H|$ (\texttt{lagrange\_theorem}), and hence $|H| \mid |G|$ (\texttt{card\_subgroup\_dvd}).
\item For any normal subgroup $N \trianglelefteq G$, $|G| = |G/N| \cdot |N|$ (\texttt{card\_eq\_mul\_quot}).
\end{enumerate}
\end{theorem}
\begin{proof}
Partition \texttt{elems} into disjoint left cosets $g H$ indexed by distinct quotient classes via \texttt{dedup}. Each coset list has length $|H|$ and is duplicate-free by left cancellation. The \texttt{nodup\_flatMap\_disjoint} and \texttt{length\_flatMap\_const} lemmas yield $|G| = |\mathrm{reps}| \cdot |H|$. For~(2), take $\mathrm{reps}$ directly to be the enumeration of $G/N$.
\end{proof}

\begin{theorem}[Existence of Composition Series]
Every finite group $G$ admits a composition series (\texttt{exists\_composition\_series}).
\end{theorem}
\begin{proof}
By strong induction on $|G|$. If $|G| = 1$, the length-$0$ series suffices. Otherwise $|G| > 1$, so by finite ascent along proper normal subgroups (\texttt{exists\_maximal\_normal}) there exists a maximal proper normal subgroup $N \trianglelefteq G$ with $|N| < |G|$ (\texttt{card\_lt\_of\_ssubgroup}). The induction hypothesis gives a composition series $s_N$ of $N$; lifting each term of $s_N$ into $G$ (\texttt{liftSub}) and prepending $\top$ produces a subnormal series of $G$ whose leading factor $G/N$ is simple by \texttt{quot\_isSimple\_iff\_maximal} and whose remaining factors are isomorphic to those of $s_N$ via \texttt{liftSub\_factor\_iso}.
\end{proof}

\section{Applications: Prime Factorization Uniqueness and $S_3$}

Section~8 defines \texttt{IsPrime p} ($2 \le p$ and every divisor of $p$ is $1$ or $p$) and deduces from Lagrange's theorem that every group of prime order is simple (\texttt{isSimple\_of\_prime\_card}). We construct the additive cyclic groups $\mathbb{Z}/n\mathbb{Z}$ (\texttt{ZMod n hn}) of order $n$ (\texttt{card\_zmod}), proving simplicity of $\mathbb{Z}/p\mathbb{Z}$ for prime $p$ (\texttt{zmod\_prime\_isSimple}).

For any list of primes $ps = [p_0, \dots, p_{k-1}]$ with product $n = \prod_i p_i$ (\texttt{listProd ps}), the prefix products $d_i = \prod_{j<i} p_j$ (\texttt{prefixProd ps i}) divide $n$ and define the chain of subgroups $d_i \mathbb{Z} / n \mathbb{Z}$ (\texttt{zmodDivSub}). Each consecutive quotient satisfies $(d_i \mathbb{Z} / n \mathbb{Z}) / (d_i p_i \mathbb{Z} / n \mathbb{Z}) \simeq^* \mathbb{Z}/p_i\mathbb{Z}$ (\texttt{zmod\_step\_iso}), yielding a composition series of $\mathbb{Z}/n\mathbb{Z}$ whose $i$-th factor is isomorphic to $\mathbb{Z}/p_i\mathbb{Z}$ (\texttt{zmod\_exists\_composition\_series\_of\_primes}).

\begin{corollary}[Uniqueness of Prime Factorization]
Let $ps$ and $qs$ be lists of primes with $\mathrm{listProd}(ps) = \mathrm{listProd}(qs)$. Then there exists a bijection $e : \mathrm{Fin}\,|ps| \to \mathrm{Fin}\,|qs|$ such that $ps_i = qs_{e(i)}$ for all $i$ (\texttt{prime\_factorization\_unique}).
\end{corollary}
\begin{proof}
Construct the prime-filtered composition series $s$ of $\mathbb{Z}/(\mathrm{listProd}\,ps)\mathbb{Z}$ and $t$ of $\mathbb{Z}/(\mathrm{listProd}\,qs)\mathbb{Z}$. Transport $t$ along the equality isomorphism into $\mathbb{Z}/(\mathrm{listProd}\,ps)\mathbb{Z}$ to obtain $t'$, preserving all factor isomorphism classes. Applying \texttt{jordan\_holder} to $s$ and $t'$ yields a bijection $e$ with $\mathbb{Z}/ps_i\mathbb{Z} \simeq^* \mathbb{Z}/qs_{e(i)}\mathbb{Z}$; comparing orders via \texttt{MulEquiv.card\_eq} and \texttt{card\_zmod} gives $ps_i = qs_{e(i)}$.
\end{proof}

Section~9 instantiates the entire framework on a concrete non-abelian finite group: the symmetric group $S_3$ (\texttt{S3}) of order~$6$ (\texttt{s3\_card}), defined by its explicit $6$-element Cayley table and verified to satisfy all group axioms by exhaustive case analysis. We prove $S_3$ is non-abelian (\texttt{s3\_nonabelian}, witnessed by $r_1 \star s_0 \ne s_0 \star r_1$), verify normality of the alternating subgroup $A_3 = \{\mathrm{id}, r_1, r_2\}$ (\texttt{A3\_normal}), establish $A_3 \simeq^* \mathbb{Z}/3\mathbb{Z}$ (\texttt{A3\_iso\_zmod3}) and $S_3 / A_3 \simeq^* \mathbb{Z}/2\mathbb{Z}$ (\texttt{S3\_quot\_A3\_iso\_zmod2}), and assemble the composition series \texttt{s3Series}: $S_3 \trianglerighteq A_3 \trianglerighteq \{\mathrm{id}\}$ with factors $\mathbb{Z}/2\mathbb{Z}$ and $\mathbb{Z}/3\mathbb{Z}$ (\texttt{s3\_composition\_series\_factors}, \texttt{s3Series\_isComposition}). By \texttt{jordan\_holder} and \texttt{jordan\_holder\_length\_eq}, \emph{every} composition series $t$ of $S_3$ satisfies $t.\mathrm{len} = 2$ and $\mathrm{SeriesEquiv}\,t\,\texttt{s3Series}$ (\texttt{s3\_any\_composition\_series\_equiv}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{JordanHolder.lean} (3{,}155 lines, 141{,}651 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 34 audited declarations recorded verbatim in \texttt{anc/verification.log}:
\begin{itemize}
\item 3 declarations use no axioms at all (\texttt{mul\_inv\_rev}, \texttt{ker\_normal}, \texttt{s3\_nonabelian});
\item 1 declaration uses only \texttt{propext} (\texttt{s3\_card});
\item 1 declaration uses only \texttt{Classical.choice} (\texttt{MulEquiv.ofBijective});
\item 1 declaration uses only \texttt{Quot.sound} (\texttt{seriesEquiv\_refl});
\item 3 declarations use only \texttt{propext, Quot.sound} (\texttt{quotMk\_eq\_iff}, \texttt{normal\_correspondence\_iff}, \texttt{seriesEquiv\_trans});
\item 25 declarations use only \texttt{propext, Classical.choice, Quot.sound}.
\end{itemize}
Table~\ref{tab:axioms} lists all 34 audited declarations from \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Inverse of product & \texttt{mul\_inv\_rev} & (none) \\
Kernel is normal & \texttt{ker\_normal} & (none) \\
$S_3$ is non-abelian & \texttt{s3\_nonabelian} & (none) \\
Order of $S_3$ is $6$ & \texttt{s3\_card} & \texttt{propext} \\
Bijective hom is iso & \texttt{MulEquiv.ofBijective} & \texttt{Classical.choice} \\
Series equivalence refl. & \texttt{seriesEquiv\_refl} & \texttt{Quot.sound} \\
Quotient equality iff & \texttt{quotMk\_eq\_iff} & \texttt{propext, Quot.sound} \\
Correspondence theorem & \texttt{normal\_correspondence\_iff} & \texttt{propext, Quot.sound} \\
Series equivalence trans. & \texttt{seriesEquiv\_trans} & \texttt{propext, Quot.sound} \\
First Isomorphism Thm. & \texttt{first\_iso\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
First Iso. (surj. form) & \texttt{first\_iso\_of\_surj} & \texttt{propext, Classical.choice, Quot.sound} \\
Second Isomorphism Thm. & \texttt{second\_iso\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Third Isomorphism Thm. & \texttt{third\_iso\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
$G/N$ simple iff maximal & \texttt{quot\_isSimple\_iff\_maximal} & \texttt{propext, Classical.choice, Quot.sound} \\
Zassenhaus butterfly & \texttt{zassenhaus\_butterfly} & \texttt{propext, Classical.choice, Quot.sound} \\
Schreier refines $s$ & \texttt{schreierRefine\_isRefinement} & \texttt{propext, Classical.choice, Quot.sound} \\
Schreier refines equiv. & \texttt{schreierRefine\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Schreier Refinement Thm. & \texttt{schreier\_refinement} & \texttt{propext, Classical.choice, Quot.sound} \\
Series equivalence symm. & \texttt{seriesEquiv\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Equiv. series same len. & \texttt{seriesEquiv\_len\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange's Theorem & \texttt{lagrange\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Subgroup order divides $|G|$ & \texttt{card\_subgroup\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
$|G| = |G/N|\,|N|$ & \texttt{card\_eq\_mul\_quot} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict subgroup order & \texttt{card\_lt\_of\_ssubgroup} & \texttt{propext, Classical.choice, Quot.sound} \\
Iso. preserves order & \texttt{MulEquiv.card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence of comp. series & \texttt{exists\_composition\_series} & \texttt{propext, Classical.choice, Quot.sound} \\
Jordan--H\"older Thm. & \texttt{jordan\_holder} & \texttt{propext, Classical.choice, Quot.sound} \\
Jordan--H\"older len. eq. & \texttt{jordan\_holder\_length\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime order is simple & \texttt{isSimple\_of\_prime\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}/p\mathbb{Z}$ is simple & \texttt{zmod\_prime\_isSimple} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}/n\mathbb{Z}$ prime series & \texttt{zmod\_exists\_composition\_series\_of\_primes} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime factor. uniqueness & \texttt{prime\_factorization\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
$S_3$ series factors & \texttt{s3\_composition\_series\_factors} & \texttt{propext, Classical.choice, Quot.sound} \\
All $S_3$ comp. series equiv. & \texttt{s3\_any\_composition\_series\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 34-declaration Lean~4.37.1 kernel axiom audit of \texttt{JordanHolder.lean} (namespace \texttt{JordanHolder}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{rotman1995}
J.~J. Rotman, \emph{An Introduction to the Theory of Groups}, 4th ed., Graduate Texts in Mathematics, vol.~148, Springer, 1995.
\bibitem{dummit2004}
D.~S. Dummit and R.~M. Foote, \emph{Abstract Algebra}, 3rd ed., John Wiley \& Sons, 2004.
\bibitem{hungerford1974}
T.~W. Hungerford, \emph{Algebra}, Graduate Texts in Mathematics, vol.~73, Springer, 1974.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}